\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem,booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\definecolor{linkink}{RGB}{21,71,103}
\definecolor{accent}{RGB}{5,101,98}
\definecolor{rededge}{RGB}{171,42,44}
\definecolor{blueedge}{RGB}{24,79,146}
\hypersetup{colorlinks=true,linkcolor=linkink,citecolor=accent,urlcolor=linkink,
  pdftitle={Exact Matching on Distance-Hereditary Graphs},
  pdfauthor={Yuya Ryuzaki},pdfsubject={Graph algorithms and computational complexity}}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newcommand{\EM}{\textnormal{\textsc{Exact \mbox{Matching}}}}
\newcommand{\PM}{\mathcal{M}}
\newcommand{\classC}{\mathcal{C}}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\sym}{\mathbin{\triangle}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\clw}{\operatorname{cw}}
\newcommand{\lcw}{\operatorname{lcw}}
\newcommand{\lrw}{\operatorname{lrw}}
\newcommand{\rw}{\operatorname{rw}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\papertitle}{Exact Matching on Distance-Hereditary Graphs}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}}
\tikzset{vtx/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=4.8pt,line width=.7pt},
    redline/.style={draw=rededge,line width=1.05pt},
    blueline/.style={draw=blueedge,densely dashed,line width=.75pt}}
\title{\vspace{-1.6em}\bfseries\papertitle}
\author{Yuya Ryuzaki}
\date{December 25, 2026}
\begin{document}
\maketitle
\begin{abstract}
Given a graph with red and blue edges, \EM{} asks whether the graph has a perfect matching with exactly $k$ red edges. Let $F$ be a four-cycle with one extra vertex adjacent to exactly three vertices of the cycle. We give a deterministic polynomial-time algorithm for distance-hereditary graphs with no induced copy of $F$. These include Ptolemaic and bipartite distance-hereditary graphs. On distance-hereditary graphs of clique number three, the problem is already equivalent to unrestricted \EM{}.

Even on Ptolemaic graphs, the only attainable even counts can be $0$ and $2m$ for arbitrarily large $m$. We show that the absence of a prescribed parity in a sufficiently wide interval has an affine certificate over $\F$. We prove its existence by gluing affine functions across clique separators and test for it using the forbidden-sums theorem of Gu, You and Zhang.
\end{abstract}

\section{Introduction}\label{sec:intro}

Whether \EM{} admits a deterministic polynomial-time algorithm remains open for general graphs. How much can we restrict the graph and still encode every instance of the problem? We impose all restrictions on the underlying uncolored graph and allow arbitrary edge colors.

\subsection{Main results}

Here $\mathrm{P}$ denotes deterministic polynomial time. All equivalences are under polynomial-time reductions.

\begin{itemize}[leftmargin=1.45em,itemsep=5pt,parsep=0pt,topsep=5pt]
\item \textbf{Distance-hereditary graphs.} \EM{} is in $\mathrm{P}$ if no induced four-cycle has an outside vertex adjacent to exactly three vertices of the cycle. This covers Ptolemaic graphs and bipartite distance-hereditary graphs (Theorem~\ref{thm:main}).

\item \textbf{Clique number.} Within distance-hereditary graphs, \EM{} is in $\mathrm{P}$ for clique number at most $2$. For clique number $3$, it is equivalent to the general problem (Theorems~\ref{thm:main} and~\ref{thm:lower}).

\item \textbf{Clique-width.} For width at most $2$ (cographs), \EM{} is in $\mathrm{P}$. For width at most $3$, it is equivalent to the general problem. A deterministic FPT algorithm parameterized by clique-width would therefore put general \EM{} in $\mathrm{P}$ (Corollary~\ref{cor:cw}).

\item \textbf{Linear rank-width.} For width at most $1$ (thread graphs), \EM{} is in $\mathrm{P}$. For width at most $2$, it is equivalent to the general problem. The latter reduction uses graphs outside the distance-hereditary class (Theorem~\ref{thm:linear}).

\item \textbf{Beyond cographs.} \EM{} is in $\mathrm{P}$ on $P_4$-tidy graphs, including $P_4$-sparse and $P_4$-reducible graphs (Theorem~\ref{thm:linear}).
\end{itemize}

\subsection{Precise statements}

A graph is \emph{distance-hereditary} if every induced path is a shortest path between its endpoints. These are exactly the graphs of rank-width at most one~\cite{Oum}.

For $i\in\{3,4\}$ let $F_i$ be an induced four-cycle together with one more vertex adjacent to exactly $i$ vertices of that cycle. Write $F=F_3$, so $F=\overline{P_3\sqcup K_2}$. Throughout, $H$-free means having no induced copy of $H$. Let $\classC$ be the class of $F$-free distance-hereditary graphs.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \t/\dx in {3/0,4/6.7}{
\begin{scope}[xshift=\dx cm]
\draw[thick] (0,0) rectangle (2.1,1.55);
\foreach \x/\y in {0/0,2.1/0,2.1/1.55}{\draw[accent,thick] (1.05,.775)--(\x,\y);}
\ifnum\t=4 \draw[accent,thick] (1.05,.775)--(0,1.55);\fi
\foreach \x/\y in {0/0,2.1/0,2.1/1.55,0/1.55}{\node[vtx] at (\x,\y) {};}
\fill[accent] (1.05,.775) circle (2.65pt);
\ifnum\t=3 \node[anchor=west] at (2.42,.775) {$F=F_3$};
\else \node[anchor=west] at (2.42,.775) {$F_4$};\fi
\end{scope}}
\end{tikzpicture}
\caption{The class $\classC$ excludes $F$ and allows $F_4$. The graphs in Theorem~\ref{thm:lower} contain $F$ and exclude $F_4$.}\label{fig:obstructions}
\end{figure}

\begin{theorem}\label{thm:main}
\EM{} is solvable in deterministic polynomial time on $\classC$. In particular, this holds for Ptolemaic graphs and bipartite distance-hereditary graphs.
\end{theorem}

Ptolemaic graphs are the chordal distance-hereditary graphs~\cite{UU}. They exclude $F$ because of its induced four-cycle, whereas bipartite graphs exclude it because of its triangles. The following result concerns what happens when we allow $F$ but still exclude $F_4$.

\begin{theorem}\label{thm:lower}
There is a polynomial-time many-one reduction from unrestricted \EM{} to \EM{} on $F_4$-free distance-hereditary graphs of clique number three, linear rank-width at most three and clique-width at most three. The output has an induced matching whose deletion leaves a bipartite distance-hereditary graph. The reduction can supply the width decompositions.
\end{theorem}

A triangle-free distance-hereditary graph is bipartite, since a shortest odd cycle is induced and distance-hereditary graphs have no induced cycle of length at least five. Theorem~\ref{thm:main} thus applies when the clique number is at most two. Theorem~\ref{thm:lower} shows that increasing this bound by one suffices to encode arbitrary inputs.

\begin{theorem}\label{thm:linear}
\EM{} is solvable in deterministic polynomial time on $P_4$-tidy graphs and on graphs of linear rank-width at most one. Unrestricted \EM{} reduces in polynomial time to graphs of linear rank-width at most two, with an ordering witnessing the bound.
\end{theorem}

For the inclusions among the $P_4$ classes see~\cite{GRT}, and for the characterization of thread graphs see~\cite{AFP}. The reduction for linear rank-width two produces long induced cycles. It leaves open the case of distance-hereditary graphs of linear rank-width at most two.

\begin{corollary}\label{cor:cw}
At clique-width at most two, \EM{} is in deterministic polynomial time. At clique-width at most three it is equivalent to unrestricted \EM{}. Consequently, deterministic XP and deterministic FPT parameterized by clique-width are each equivalent to a deterministic polynomial-time algorithm for unrestricted \EM{}, even if a clique-width expression is supplied.
\end{corollary}
\begin{proof}
The graphs of clique-width at most two are the cographs~\cite{CO}. Apply Theorems~\ref{thm:linear} and~\ref{thm:lower}. An XP algorithm has constant polynomial exponent on the images of the latter reduction. Conversely, any polynomial-time algorithm for unrestricted inputs is fixed-parameter tractable.
\end{proof}

\subsection{Related work}

Papadimitriou and Yannakakis introduced \EM{} in 1982~\cite{PY}. Mulmuley, Vazirani and Vazirani gave a randomized parallel algorithm~\cite{MVV}. Goel recently gave a deterministic $2^{n^{o(1)}}$-time algorithm on general $n$-vertex graphs~\cite{Goel}.

El Maalouly, Steiner and Wulf studied the role of parity and gave an FPT algorithm parameterized by the independence number~\cite{ESW}. El Maalouly, Haslebacher and Wulf gave deterministic algorithms for several classes including complete multipartite graphs, chain graphs and graphs of bounded neighborhood diversity~\cite{EHW}. Their chord conditions ensure an interpolation property for red counts of a fixed parity. Our class $\classC$ contains graphs that violate even a bounded-gap version of this property.

Short augmenting paths and disjoint cycles have been used to interpolate between perfect matchings under expansion and degree conditions~\cite{RyuShort,RyuBip,Gaj}. Here we obtain bounded changes by decomposing alternating cycles inside induced subgraphs. The local operation of switching on a four-cycle also occurs in the study of the switch chain for perfect matchings~\cite{DM}. We use connectivity under switches, with no assumption on mixing time.

Our optimization subroutine is the fixed-forbidden-set theorem of Gu, You and Zhang~\cite{GYZ}. Its important feature for us is that edge costs and group labels may be chosen independently. We use groups of order at most three. We also give a proof for bipartite distance-hereditary graphs using only ordinary weighted matching and shortest paths.

\subsection{Proof outline}

Suppose any two perfect matchings can be joined by flips of length at most six, and this remains true under vertex deletions. Starting from a hypothetical solution, we can reserve a constant number of disjoint cycles with a common absolute gain $p\in\{1,2,3\}$, unless a bounded number of its edges already suffices to determine the remaining count. Guessing the cycles reduces the problem to finding a count in an interval with a prescribed residue modulo $p$ (Section~\ref{sec:reserve}).

For thread graphs and $P_4$-tidy graphs, odd chords in short subpaths bound the gaps within a residue class (Section~\ref{sec:chords}). For bipartite distance-hereditary graphs, we obtain a parity gap bound of 18 by changing the quadrangulation of an alternating cycle (Section~\ref{sec:bip}).

The harder case is $\classC$. Four-cycle flips suffice, yet its Ptolemaic members can have just two even counts, $0$ and $2m$, for arbitrarily large $m$ (Section~\ref{sec:certificate}). When an interval misses a prescribed parity, we prove that the indicator of that parity \emph{below} the interval is affine in the matching. A structural decomposition isolates the pieces with bounded gaps (Section~\ref{sec:structure}). Across a clique separator, we align two local affine representations by modifying their edge coefficients without changing their values on perfect matchings (Sections~\ref{sec:alignment} and~\ref{sec:glue}). Finally, Section~\ref{sec:reductions} gives the reductions and explains the width bounds.
\section{From an exact count to an interval}\label{sec:reserve}

Write $\PM(G)$ for the perfect matchings of a finite simple graph $G$, and $c_e\in\{0,1\}$ for the indicator that $e$ is red. For any edge set $X$ put $r(X)=\sum_{e\in X}c_e$. A count is \emph{attainable} if it equals $r(M)$ for some $M\in\PM(G)$. The empty graph has one perfect matching of count zero. We can reject an odd order, an infeasible perfect matching instance, or a target outside $[0,|V(G)|/2]$ at the outset.

\begin{theorem}[Gu, You and Zhang {\cite[Theorem 1.1]{GYZ}}, special case]\label{thm:gyz}
For $p\in\{2,3\}$, suppose each edge has a rational cost and a label in $\Z/p\Z$. A cheapest perfect matching of specified label sum can be found in deterministic polynomial time, or infeasibility can be reported.
\end{theorem}
Indeed, forbid all $p-1$ other sums. Negating costs gives maximization. Unless stated otherwise, the costs are $c_e$. We use ordinary weighted matching for the trivial group~\cite{Edmonds}.

A \emph{flip} on an $M$-alternating cycle $C$ replaces $M$ by $M\sym E(C)$. Its \emph{gain} is the change in red count. On a cycle of length $2d$ the absolute gain is at most $d$. A class has the \emph{short flip property} with parameter $D$ if in each graph in the class every two perfect matchings are joined by a sequence of flips of length at most $2D$.

\begin{lemma}[Reserving cycles]\label{lem:reserve}
Let a hereditary class have the short flip property with $D\in\{2,3\}$. Fix $B=12$. To solve \EM{} in deterministic polynomial time it suffices to decide, on induced subgraphs, whether some perfect matching $M$ satisfies
\begin{equation}\label{eq:interval}
 U-Bp\le r(M)\le U,\qquad r(M)\equiv U\pmod p
\end{equation}
for a given integer $U$ and $1\le p\le D$.
\end{lemma}
\begin{proof}
The algorithm tries two kinds of guesses.
\begin{enumerate}[label=(\roman*)]
\item Fix any matching of at most $D^2(B-1)$ edges. Delete its endpoints, find a minimum-red perfect matching of the remainder if one exists, and test the combined count.
\item Guess $B$ pairwise vertex-disjoint even cycles of length at most $2D$ such that on each cycle the two alternating edge sets differ in red count by the same positive integer $p$. Write $a$ for the sum of the smaller counts. Delete these cycles' vertices and test~\eqref{eq:interval} with $U=k-a$.
\end{enumerate}
A successful guess is sound. In case (ii) the cycles can contribute exactly the values $a+pj$ for $0\le j\le B$ by independent choices. Thus the residual matching can be completed to count $k$.

For completeness, consider a perfect matching of count $k$. Maintain a fixed part and a perfect matching on the remaining vertices, with combined count $k$. If the residual graph has a perfect matching of a different count, take a sequence of short flips leading to it. Stop immediately before the first nonzero gain. The current matching still has the required residual count. Fix its edges on the cycle of that next flip and remove the vertices of the cycle. Record both alternating edge sets. This description uses a solution only to prove the existence of a successful guess.

If the residual count becomes unique within $D(B-1)$ steps, the edges fixed so far form a guess of type (i). Otherwise we can perform $D(B-1)+1$ steps. At least $B$ of the recorded absolute gains coincide, since they lie in $\{1,\ldots,D\}$. Keep just these $B$ cycles. The edges fixed on all other cycles together with the final residual matching witness a successful guess of type (ii).

For $n=|V(G)|$, there are $O(n^{2D^2(B-1)})$ guesses of type (i) and $O(n^{2DB})$ of type (ii). These crude bounds suffice for polynomial time.
\end{proof}

For a residue $b$ modulo $p$, list the distinct attainable counts congruent to $b$ in increasing order. A \emph{gap} is the difference between successive entries. If every gap is at most $Bp$, then~\eqref{eq:interval} holds exactly when the list for $U\bmod p$ is nonempty, its minimum is at most $U$, and its maximum is at least $U-Bp$. Otherwise consecutive entries would straddle the entire closed interval. Theorem~\ref{thm:gyz} computes the two extrema with labels $c_e\bmod p$. For $p=1$ the short flip property itself bounds the gaps by $D$, by following a flip sequence from a minimum to a maximum.

All positive results below give witnesses. In a hereditary class, try each edge at a chosen vertex, delete both endpoints, and subtract the edge's red indicator from the target. A positive decision on a smaller instance certifies a choice that can be kept. Repeating this procedure uses polynomially many calls.

\section{Odd chords and residue gaps}\label{sec:chords}

A chord of a path is an edge between nonconsecutive vertices. On a path or an even cycle a chord is \emph{odd} if its endpoints are at odd distance along the path or cycle. In an alternating even cycle, one arc cut off by an odd chord starts and ends with matching edges. Flip on that arc closed by the chord, then on the other arc closed by the same chord. This realizes the flip on the original cycle by two shorter flips. In particular, if every even cycle longer than $2D$ has an odd chord, induction and the cycle decomposition of the symmetric difference give the short flip property.

\begin{lemma}[Gaps from local chords]\label{lem:gap}
Let $h\ge 4$. Suppose that on every even cycle of length greater than $h$, every segment of $h$ consecutive vertices has an odd chord with both ends in the segment and at distance at least three along it. Then every gap in any residue class modulo $p\ge1$ is at most
\[
                         (h-1)(2p-1).
\]
\end{lemma}
\begin{proof}
Let $a<b$ be successive counts in the given residue class. Among pairs $P,Q$ in this class with $r(P)\le a$ and $r(Q)\ge b$, minimize $|P\sym Q|$. We will repeatedly use the following observation. A perfect matching of that residue containing all common edges, some edge of $P\setminus Q$ and some edge of $Q\setminus P$ is impossible. It would be closer in symmetric difference to both matchings than they are to each other. Its count is either at most $a$ or at least $b$, contradicting the choice of the pair.

On each cycle of $P\sym Q$ of length $s>h$ take $\floor{s/h}$ disjoint segments of $h$ vertices. On a shorter cycle, including $s=h$, take the whole cycle as one segment. Each segment supplies a flip from $P$ or $Q$ that acquires at least one edge of the opposite matching. For a proper segment use an odd chord and the subpath between its ends, choosing the matching that contains both end edges. For a whole cycle either matching works.

If there are at least $2p$ segments, choose $p$ flips from the same matching. Among the $p+1$ prefix sums of their gains, starting at zero, two agree modulo $p$. Perform the intervening nonempty set of flips. They are vertex-disjoint and at least one segment remains unused. We have kept an edge of the starting matching on the difference and gained an edge of the opposite matching, contrary to the observation above.

Thus there are at most $2p-1$ segments. For even $s>h$, writing $q=\floor{s/h}$ gives $s\le (2h-2)q$. For $q=1$ this follows from evenness, and for $q\ge2$ from $s\le qh+h-1$. A whole short cycle also has at most $2h-2$ vertices. Consequently
\[
 b-a\le r(Q)-r(P)\le |P\sym Q|/2\le (h-1)(2p-1).\qedhere
\]
\end{proof}

\subsection{Linear rank-width one}

The \emph{cut-rank} of $X\subseteq V(G)$ is the rank over $\F$ of the adjacency matrix between $X$ and $V(G)\setminus X$. The linear rank-width $\lrw(G)$ is the least possible maximum cut-rank of a prefix of a vertex ordering. Restricting an ordering to an induced subgraph does not increase this maximum.

\begin{lemma}\label{lem:ordered}
In a 2-connected graph with an ordering of cut-rank at most one, suppose $x<y$, vertex $x$ has a neighbor to its right and $y$ has a neighbor to its left. Then $xy$ is an edge.
\end{lemma}
\begin{proof}
At every prefix cut, all nonzero rows are identical. If the last right neighbor $t$ of $x$ is not the last vertex, consider the cut just before $t$. The row of $x$ has a single one at $t$, so deleting $t$ separates the earlier vertices from the later ones. Hence $x$ sees the last vertex. At the cut just before $y$, the row of $x$ is therefore nonzero. A left neighbor of $y$ provides a nonzero row with a one at $y$, proving the assertion.
\end{proof}

\begin{lemma}\label{lem:thread}
On graphs of linear rank-width at most one we may take $D=3$ in Lemma~\ref{lem:reserve} and $h=8$ in Lemma~\ref{lem:gap}.
\end{lemma}
\begin{proof}
Restrict the ordering to the vertices of a simple even cycle. The induced graph is 2-connected. Consider either the entire cycle of length at least eight, or a seven-edge segment of a cycle of length at least ten. Color the chosen vertices alternately black and white along the cycle. Partition the edges between opposite colors on these vertices according to the color of their earlier endpoint in the ordering.

Within each part, the right neighborhoods of the earlier endpoints are nested. Indeed, for two such endpoints $x<x'$, every right neighbor of $x'$ in this part is also a neighbor of $x$ by Lemma~\ref{lem:ordered}. Thus neither part, viewed as a graph on the chosen vertices, contains an induced $2K_2$.

If the chosen cycle or segment has no odd chord, all edges in the two parts belong to that cycle or path. A subgraph of a path or a cycle of length at least eight with no induced $2K_2$ has at most three edges. Two nontrivial components would give an induced $2K_2$, as would a path component with at least four edges or the entire cycle. The two parts therefore cover at most six edges, a contradiction in both cases.
\end{proof}

\subsection{Graphs with few induced four-vertex paths}

For a four-set $A$ inducing $P_4$, a \emph{partner} is a vertex outside $A$ whose addition yields another induced $P_4$ on the five vertices. A graph is $P_4$-tidy if every such $A$ has at most one partner~\cite{GRT}. The class is hereditary. In $P_4$-sparse graphs each five-set contains at most one induced $P_4$, so there are no partners. In $P_4$-reducible graphs each vertex belongs to at most one induced $P_4$.

\begin{lemma}\label{lem:tidy}
Every seven-vertex path in a $P_4$-tidy graph has an odd chord.
\end{lemma}
\begin{proof}
We give the full finite check. Number the vertices $0,\ldots,6$ along a putative counterexample. The six path edges are present, and nonconsecutive pairs at odd distance are absent. The nine pairs at even distance are free. For each subset of those pairs, form the family $\mathcal P$ of four-sets with induced degree sequence $(1,1,2,2)$. These are exactly the induced copies of $P_4$. The following pseudocode counts the possibilities by their largest number of partners. All sets of edges consist of unordered pairs.
\begin{center}
\begin{minipage}{.95\linewidth}
\small
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\kill
$E_0\gets\{\{i,i+1\}:0\le i<6\}$, \quad
$T\gets\{\{i,j\}:0\le i<j\le6,\ j-i\text{ even}\}$\\
$N[0],N[1],N[2],N[3]\gets 0,0,0,0$\\
\textbf{for each} $S\subseteq T$ \textbf{do}\\
\> $\mathcal P\gets\emptyset$\\
\> \textbf{for each} four-set $A\subseteq\{0,\ldots,6\}$ \textbf{do}\\
\>\> $d\gets\operatorname{sort}\bigl((|\{y\in A:\{x,y\}\in E_0\cup S\}|)_{x\in A}\bigr)$\\
\>\> \textbf{if} $d=(1,1,2,2)$ \textbf{then} $\mathcal P\gets\mathcal P\cup\{A\}$\\
\> $j\gets0$\\
\> \textbf{for each} $A\in\mathcal P$ \textbf{do}\\
\>\> $j\gets\max\bigl(j,|\bigcup_{B\in\mathcal P,\ |A\cap B|=3}(B\setminus A)|\bigr)$\\
\> $N[j]\gets N[j]+1$
\end{tabbing}
\end{minipage}
\end{center}
The union counts distinct partners, since any second four-set on five vertices intersects the first in three vertices. The resulting vector is $(0,0,12,500)$. Hence each of the $2^9$ cases has a four-set with at least two partners.
\end{proof}

In particular Lemma~\ref{lem:tidy} gives $D=3$ and $h=7$ for $P_4$-tidy graphs. For both classes in this section, $(h-1)(2p-1)\le12p$ for $p\le3$. Lemmas~\ref{lem:reserve} and~\ref{lem:gap}, with Theorem~\ref{thm:gyz}, prove the algorithmic part of Theorem~\ref{thm:linear}. Neither the ordering nor a structural decomposition is required as input.

\section{Parity gaps in bipartite distance-hereditary graphs}\label{sec:bip}

In a bipartite distance-hereditary graph, every cycle of length at least six has a chord, necessarily odd. Thus $D=2$ suffices. We need one additional fact. Every six-cycle has at least two chords. If the only chord of a cycle numbered $0,\ldots,5$ were $03$, the induced path $1,2,3,4,5$ would have a two-edge shortcut through $0$.

\begin{lemma}\label{lem:bipgap}
In a bipartite distance-hereditary graph, every gap within either parity class is at most $18$.
\end{lemma}
\begin{proof}
Choose $a,b,P,Q$ as in Lemma~\ref{lem:gap}, now with $p=2$. The minimality observation in that proof applies. There are at most two cycles in $P\sym Q$. Otherwise, among the first two cycles we could flip one of even gain or both of odd gain, leaving a third cycle untouched.

Suppose a cycle $C$ of $P\sym Q$ has length $s\ge20$. Each chord cuts off two arcs along $C$. Call the arc whose first and last edges are in $P$ the $P$-arc and the other the $Q$-arc.

\smallskip\noindent
\emph{Disjoint arcs.}
Two vertex-disjoint arcs on the same side cannot leave any vertex of $C$ uncovered. Indeed, each arc together with its chord gives a flip on that side. One flip of even gain or two of odd gain preserve parity and acquire edges of the other matching. Every vertex of a flipped arc is matched within that arc before the flip. Hence an uncovered vertex retains an edge of the starting matching. This contradicts minimality.

\smallskip\noindent
\emph{The two ears.}
Draw $C$ as a convex polygon. Split recursively along chords present in the graph until all faces are quadrilaterals. The dual graph of the quadrilaterals, with adjacency across a chosen diagonal, is a tree. A leaf gives an \emph{ear}, an arc of three boundary edges. Distinct ears are edge-disjoint. Ears on the same side are even vertex-disjoint, since at a shared endpoint they would both use its unique boundary edge of that matching. Two such ears would leave vertices uncovered. Thus every quadrangulation has exactly two ears, one $P$-ear $A$ and one $Q$-ear $B$, and its dual tree is a path.

\smallskip\noindent
\emph{Nested arcs.}
Follow the diagonals in order from $A$ to $B$. They all separate the ears. Their arcs containing $A$ are nested, with lengths $3,5,\ldots,s-3$ in boundary edges, since each internal quadrilateral adds two boundary edges. For any such length $d\ge7$, the arc containing $A$ must be a $P$-arc. Otherwise the complementary arc is a $P$-arc edge-disjoint from $A$, hence vertex-disjoint from $A$ by the same endpoint argument. Together they leave $d-1-4\ge2$ vertices uncovered.

\smallskip\noindent
\emph{Changing the quadrangulation.}
Consider the four diagonals for $d=7,9,11,13$. In each step we extend the arc by two edges. Extending by one at each end would change its side. Thus the three steps form a word in $L,R$, indicating the end extended by two edges.

Take two consecutive steps. The two corresponding quadrilaterals form a hexagon. Its shared diagonal can be replaced by another diagonal of the hexagon, since every six-cycle has at least two chords. Each such chord splits it into quadrilaterals. This change leaves the original ears intact. The new dual tree must therefore be a path with the same end faces. In particular the new intermediate diagonal separates $A$ from $B$, its arc lies between the same two outer arcs, and that arc is still on the $P$ side.

For steps $LL$ or $RR$, only one intermediate arc has these properties, since all four edges have been added at the same end. For $LR$ or $RL$, the sole alternative is to reverse the two steps. Indeed, the numbers of edges added at the two ends in the first step must be $(2,0)$ or $(0,2)$, and these numbers determine the intermediate diagonal. Adjacent equal letters are therefore impossible. An alternating word of length three acquires adjacent equal letters on reversing its first two letters, again a contradiction.

Every cycle in the difference has length at most $18$. As there are at most two, $b-a\le |P\sym Q|/2\le18$.
\end{proof}

\begin{corollary}\label{cor:bdh}
\EM{} on bipartite distance-hereditary graphs admits a deterministic polynomial-time algorithm using ordinary weighted matching and shortest paths.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:reserve} with $D=2$. Lemma~\ref{lem:bipgap} permits the extrema test. We give the parity optimization argument to make this case independent of Theorem~\ref{thm:gyz}.

Start with a minimum-red perfect matching. Direct all unselected edges from left to right with cost $c_e$ and all selected edges from right to left with cost $-c_e$. Every directed simple cycle gives an alternating flip, so no cycle has negative cost. An optimum of the opposite parity is obtained by flipping a cheapest odd-cost directed cycle, if one exists. Indeed, the difference with any opposite-parity solution decomposes into cycles of nonnegative cost, at least one of which has odd cost.

Replace each vertex by two states recording the parity of the walk cost. Each arc adds its cost to that parity modulo two. Minimize the distance from $(v,0)$ to $(v,1)$ over all $v$. A finite optimum projects to an odd-cost closed walk. Decomposing it into simple cycles yields an odd-cost cycle of no larger cost. The reverse inequality holds since every odd-cost directed cycle lifts to such a walk. If no pair is reachable, the opposite parity is infeasible. For maximization, interchange the two colors and translate the prescribed parity using $|V(G)|/2$.
\end{proof}

\section{An affine certificate for a missing interval}\label{sec:certificate}

\subsection{Why bounded gaps do not suffice}

\begin{example}\label{ex:holes}
For every $m\ge1$ there is a Ptolemaic graph whose set of attainable counts is
\[
                       \{0,2m\}\ \cup\ \{1,3,\ldots,2m-1\}.
\]
\end{example}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \i in {0,1,2}{
\pgfmathsetmacro{\a}{3.45*\i}
\pgfmathsetmacro{\b}{3.45*(\i+1)}
\pgfmathtruncatemacro{\j}{\i+1}
\foreach \p in {-.42,.42}\foreach \q in {-.42,.42}{\draw[blueline] (\a,\p)--(\b,\q);}
\foreach \u in {1.42,2.03}{
\foreach \p in {-.42,.42}{
\draw[redline] (\a,\p)--({\a+\u},1.68);
\draw[blueline] (\b,\p)--({\a+\u},1.68);}
\node[vtx] at ({\a+\u},1.68) {};}
\node at ({\a+1.725},2.06) {$I_{\j}$};}
\foreach \i in {0,1,2,3}{
\pgfmathsetmacro{\a}{3.45*\i}
\ifnum\i=0 \draw[blueline] (\a,-.42)--(\a,.42);
\else\ifnum\i=3 \draw[blueline] (\a,-.42)--(\a,.42);
\else \draw[redline] (\a,-.42)--(\a,.42);\fi\fi
\foreach \p in {-.42,.42}{\node[vtx] at (\a,\p) {};}
\node at (\a,-.82) {$S_{\i}$};}
\end{tikzpicture}
\caption{Example~\ref{ex:holes} for $m=3$. Solid edges are red and dashed edges are blue. The only attainable even counts are zero and six.}\label{fig:chain}
\end{figure}

\begin{proof}
Take two-vertex cliques $S_0,\ldots,S_m$ and join consecutive cliques completely. For each $1\le i\le m$ add an independent pair $I_i$ with common neighborhood $S_{i-1}\cup S_i$. There are no other edges. Color red the edges from $I_i$ to $S_{i-1}$ and the edge inside each $S_j$ for $0<j<m$. Color all other edges blue. See Figure~\ref{fig:chain}.

To see distance heredity, start with a path and add a triangle on each path edge, obtaining a block graph. Duplicate each added vertex by a false twin and each path vertex by a true twin. These operations preserve distance heredity~\cite{BM}. The graph is chordal, as one may eliminate all $I_i$ first and then eliminate the remaining cliques from left to right.

After covering all vertices of the $I_i$, exactly one matching edge has both endpoints in $\bigcup_j S_j$. If that edge lies in $S_j$, the first $j$ independent pairs must match to their left, and the remaining pairs to their right. This follows by starting next to $S_j$ and working outwards. The count is $2j+\ind_{\{0<j<m\}}$. If the edge joins $S_{j-1}$ to $S_j$, then $I_j$ sends one edge each way, the earlier pairs go left and the later pairs go right. The count is $2j-1$. Each placement can be completed as described.
\end{proof}

\subsection{The certificate and its separation algorithm}

Let $L,U$ be integers with $U-L\ge24$ and let $\beta\in\F$. With one unknown $z_0$ and one unknown $z_e$ per edge, put $z(M)=z_0+\sum_{e\in M}z_e$. Consider the system over $\F$
\begin{equation}\label{eq:cert}
\begin{aligned}
 z(M)&=1+\beta+r(M) &&\text{for every $M\in\PM(G)$ with $r(M)\le U$,}\\
 z(M)&=0            &&\text{for every $M\in\PM(G)$ with $r(M)\ge L$.}
\end{aligned}
\end{equation}
Only the right-hand side of the first equation reduces $r(M)$ modulo two. All inequalities concern integer counts.

\begin{theorem}[Affine separation]\label{thm:affine}
If $G\in\classC$, system~\eqref{eq:cert} is consistent if and only if there is no perfect matching of count in $[L,U]$ and parity $\beta$.
\end{theorem}

A matching of the prescribed count range and parity forces both $z(M)=1$ and $z(M)=0$. In the absence of such a matching, the required function on $\PM(G)$ is well defined and equals
\begin{equation}\label{eq:f}
 f(M)=\ind_{\{r(M)<L\}}\ind_{\{r(M)\equiv\beta\bmod 2\}}.
\end{equation}
The content of Theorem~\ref{thm:affine} is that this function is affine in the incidence vector of $M$. We prove this in Section~\ref{sec:glue}.

\begin{proposition}\label{prop:separate}
Consistency of~\eqref{eq:cert} can be tested on any graph using $O(|E(G)|+1)$ calls to Theorem~\ref{thm:gyz} with $p=2$, and polynomial additional work.
\end{proposition}
\begin{proof}
Maintain a subsystem, initially empty. If it is inconsistent, stop. Otherwise solve it by Gaussian elimination and take any solution $z$. To find a violation of the first line, minimize $r(M)$ with edge labels $z_e+c_e$ and required sum $z_0+\beta$. Indeed, a violation over $\F$ means $z(M)=\beta+r(M)$. A minimum at most $U$ gives a violated equation. For the second line, maximize $r(M)$ with labels $z_e$ and required sum $1+z_0$. A maximum at least $L$ gives a violated equation. Infeasibility of a label sum means there is no violation on that side.

If neither test finds a violation, $z$ solves the entire system. Otherwise add one violated equation and repeat. This either causes inconsistency or strictly reduces the affine dimension of the solution set, initially $|E(G)|+1$.
\end{proof}

In particular, we need to construct neither a list of all perfect matchings nor the decomposition used to prove the existence of $z$. The distinction between labels and costs is essential in these two calls.

\section{Structure of the graphs avoiding \texorpdfstring{$F$}{F}}\label{sec:structure}

We establish two facts needed for affine separation. First, every two perfect matchings in a graph in $\classC$ are connected by four-cycle flips. Second, the graphs in $\classC$ that resist a particular clique separation have bounded parity gaps.

We use two immediate consequences of distance heredity. An induced cycle of length at least five would give a nonshortest induced path upon deletion of one vertex. Likewise a \emph{gem}, consisting of an induced four-vertex path and a vertex adjacent to all four of its vertices, is impossible. For a clique $S$ and an independent set $I$ disjoint from $S$, the sets $N(x)\cap S$ for $x\in I$ are therefore \emph{laminar}, meaning any two are nested or disjoint. Indeed, if two such sets intersect and both differences are nonempty, representatives from the two differences form the middle edge of an induced four-vertex path between the two vertices of $I$. A common neighbor in $S$ is the center of a gem.

\subsection{Clique separators and complete multipartite subgraphs}

A component of $G-S$ is \emph{full} for $S$ if each vertex of $S$ has a neighbor in it. We will split at cliques $S$ for which two full components each contain an edge. The empty clique is allowed.

\begin{lemma}\label{lem:uniform}
Let $G$ be distance-hereditary and let $G-S$ have two full components. For any component $C$ of $G-S$, all vertices of $C$ with a neighbor in $S$ have the same neighborhood $T_C$ in $S$. If $S$ is a clique then the sets $T_C$ are laminar.
\end{lemma}
\begin{proof}
Take $T_C=N(C)\cap S$. Suppose $x\in C$ sees $a\in S$ but misses $b\in T_C$. In a full component $D\ne C$ choose $z$ adjacent to $a$. A shortest $x$--$b$ path in $G[C\cup\{b\}]$ followed by a shortest $b$--$z$ path in $G[D\cup\{b\}]$ is induced. Its length is at least three, whereas $x,a,z$ has length two. This proves uniformity. Choose one representative with a neighbor in $S$ from each component with nonempty $T_C$. These representatives are independent, so for a clique $S$ the gem argument proves laminarity.
\end{proof}

\begin{lemma}\label{lem:wheel}
A 2-connected distance-hereditary graph containing both a triangle and an induced four-cycle contains $F$ or $F_4$.
\end{lemma}
\begin{proof}
First we can find a triangle and an induced four-cycle sharing an edge. To see this, choose a distinct edge from each of the two given cycles. Some simple cycle contains both edges, by subdividing the two edges and applying the two-path form of Menger's theorem to the subdivision vertices. Recursively split this cycle along chords. The resulting induced cycles are connected by edge sharing, and each chosen edge belongs to one of them. Including the two original cycles gives a sequence of induced cycles from a triangle to a four-cycle, consecutive cycles sharing an edge. All lengths are three or four, so some consecutive pair has different lengths.

Let $a,b,c,d$ be such a four-cycle in order and $x$ the third vertex of a triangle on $ab$. If $x$ misses both $c,d$, the induced path $x,a,d,c$ is longer than $x,b,c$. The two remaining possibilities give $F$ or $F_4$.
\end{proof}

\begin{lemma}\label{lem:core}
Let $G\in\classC$ be 2-connected and contain both a triangle and an induced four-cycle. There exists an induced complete multipartite subgraph on a vertex set $W$ with at least three parts, at least two of which have size at least two. Write $R$ for the union of its singleton parts. Every component $D$ of $G-W$ has neighborhood contained in $R$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:wheel}, $G$ contains $F_4$, which is complete multipartite with parts of sizes $2,2,1$. Choose $W$ inclusion-maximal among the vertex sets inducing a complete multipartite graph and containing this copy. The bounds on the parts persist.

\smallskip\noindent
\emph{Each vertex outside $W$ has a clique neighborhood in $W$.}
For any two nonadjacent vertices, their common neighborhood induces a complete multipartite graph. In fact an induced $K_2\sqcup K_1$ in that neighborhood, together with the two vertices, would give $F$. In the absence of $K_2\sqcup K_1$, equality or nonadjacency is an equivalence relation, with the parts as its classes.

Suppose $y\notin W$ sees two vertices $a,b$ of the same part $A$. The common neighborhood of $a,b$ contains $(W\setminus A)\cup\{y\}$. Thus $y$ sees either all of $W\setminus A$, or all of it except one entire part $B$. In the first case choose two vertices in a different nonsingleton part and apply the same observation to their common neighborhood. Since $y$ sees $a$, it must see all of $A$. In the second case take $c\in B$ and a vertex $z$ of a third part. If $y$ misses $a'\in A$, the path $y,a,c,a'$ and its common neighbor $z$ form a gem. Thus $y$ again sees all of $A$. We could add $y$ to $W$ as a new singleton in the first case, or in part $B$ in the second case. Both contradict maximality.

\smallskip\noindent
\emph{Each component outside $W$ attaches only to singleton parts.}
Put $S=N(D)\cap W$. If two vertices of $S$ were nonadjacent, they would have distance two in $G[W]$. A shortest path between them with interior in $D$ is induced, so also has length two. Its middle vertex contradicts the preceding claim. Hence $S$ is a clique. By 2-connectivity, $|S|\ge2$. At least one vertex of every nonsingleton part remains in $W\setminus S$, so this set induces a connected graph containing an edge and meeting the neighborhood of each vertex of $S$. Both $D$ and the component containing $W\setminus S$ are full for $S$. By Lemma~\ref{lem:uniform} some $y\in D$ sees all of $S$.

Suppose $u\in S$ belongs to a part with another vertex $u'$, and choose $v\in S\setminus\{u\}$. If $v$ also has a part-mate $v'$, the induced path $y,u,v',u'$ is longer than $y,v,u'$. If $v\in R$, take $c\notin S$ in a nonsingleton part different from that of $u$. The path $y,u,c,u'$ and its common neighbor $v$ form a gem. This proves $S\subseteq R$.
\end{proof}

\subsection{Four-cycle flips}

\begin{lemma}\label{lem:chordal}
In a chordal distance-hereditary graph every even cycle of length at least six has an odd chord.
\end{lemma}
\begin{proof}
Suppose such a cycle has no odd chord. By chordality it has a chord, and some arc cut off by a chord has even length at least four. Choose a shortest such arc $v_0,\ldots,v_{2t}$. Inside the arc the endpoints have a common neighbor. Indeed, in the subgraph on the arc vertices, delete the edge joining the endpoints and take a shortest path between them. If its length were at least three, restoring the edge would give an induced cycle of length at least four.

The common neighbor has even index, since an odd index would give an odd chord from one endpoint. Its distances along the arc from both endpoints must equal two, by the minimality of the arc. Thus $2t=4$. If $v_1v_3$ is present, $v_0,v_1,v_3,v_4$ induce a four-cycle. Otherwise $v_1,v_0,v_4,v_3$ form an induced path with common neighbor $v_2$. Both are impossible.
\end{proof}

\begin{lemma}\label{lem:four}
The class $\classC$ has the short flip property with $D=2$.
\end{lemma}
\begin{proof}
It suffices to simulate a flip on a single alternating cycle by four-cycle flips. Induct on its length. For length at least six an odd chord allows the inductive step. Assume there is no odd chord, and let $H$ be the graph induced by the cycle vertices. It is 2-connected. If $H$ is triangle-free, it is bipartite and some chord exists, necessarily odd. If it has no induced four-cycle it is chordal, so Lemma~\ref{lem:chordal} applies. We may therefore take $W,R$ as in Lemma~\ref{lem:core} for $H$.

Suppose first that $H$ is the complete multipartite graph on $W$. In a seven-vertex path with positions $0,\ldots,6$ the pairs at odd distance at least three include the successive pairs of
\[
                           2,\ 5,\ 0,\ 3,\ 6,\ 1,\ 4 .
\]
If all these pairs were nonedges then all seven vertices would be in one part. Thus a cycle of length at least eight has an odd chord. For a six-cycle without an odd chord, opposite vertices lie in the same part, and the parts in cyclic order are $A,B,C,A,B,C$ for distinct $A,B,C$. With $ij$ denoting an edge in cyclic numbering from zero, three switches realize the flip.
\[
 \{01,23,45\}\longrightarrow\{02,13,45\}\longrightarrow
 \{05,13,24\}\longrightarrow\{05,12,34\}.
\]

Now suppose that $H-W$ is nonempty. In particular $R\ne\emptyset$. Color the cycle vertices alternately black and white. Each vertex of $R$ sees all other vertices of $W$, so at most two vertices of $W$ have the opposite color to it. Since $|W|\ge5$, all vertices of $R$ have the same color, say black. Then $W$ has at most two white vertices. Among the at least four vertices in $W\setminus R$, at least two are black. All their neighbors in $H$ belong to $W$. Hence these two black vertices must each have the same two white neighbors along the cycle, closing a four-cycle within a longer simple cycle. This is impossible.
\end{proof}

\subsection{The pieces without a usable clique separator}

\begin{lemma}\label{lem:pieces}
Suppose $G\in\classC$ is 2-connected and no clique $S$ has two full components of $G-S$ each containing an edge. Then every gap within a parity class is at most $24$.
\end{lemma}
\begin{proof}
If $G$ is triangle-free, apply Lemma~\ref{lem:bipgap}. Otherwise we first obtain a partition $V(G)=W\sqcup I$ where $G[W]$ is complete multipartite, $I$ is independent, and the neighborhoods of the vertices of $I$ are laminar subsets of the set $R$ of singleton parts of $G[W]$.

If $G$ is chordal, it has no induced $2K_2$. Indeed, separate the two edges of an induced $2K_2$ by an inclusion-minimal vertex set $S$ disjoint from their four endpoints. Such a set exists by deleting all other vertices. The components containing the two edges are full by minimality. If two vertices of $S$ are nonadjacent, shortest paths between them with interiors in the respective components form an induced cycle of length at least four. Hence $S$ is a clique, contrary to the hypothesis. The split graph characterization of F\"oldes and Hammer~\cite{FH} now gives the partition with $W=R$ a clique, since $G$ excludes $2K_2,C_4,C_5$.

In the remaining case take $W,R$ from Lemma~\ref{lem:core}. For each component $D$ of $G-W$, its neighborhood $S\subseteq R$ is a clique. As in that lemma, the component containing $W\setminus S$ is full for $S$ and contains an edge. Hence $D$ has no edge. Thus $I=V(G)\setminus W$ is independent. In both cases laminarity follows from the gem argument.

We claim every nine-vertex path in this partition has an odd chord. Suppose otherwise. If it uses an edge between $x\in R$ and $y\in W$, orient the path with $x$ immediately before $y$. There are at least four vertices before the pair or at least four after it. In the former case the vertex three steps before $x$ must lie in $I$, since $x$ sees the rest of $W$. The vertex two steps before $x$ must then lie in $R$ and gives an odd chord to $y$. In the latter case the vertex three steps after $x$ lies in $I$ and the one four steps after $x$ lies in $R$, again giving an odd chord to $y$.

If there is no such edge, the path either stays in $W\setminus R$ or alternates between $I$ and $R$. The first case is excluded by the seven-position argument in Lemma~\ref{lem:four}. In the second case take five consecutive vertices in $R,I,R,I,R$ order. The two $I$-neighborhoods share the middle vertex and are therefore nested. One contains the other one's outer path neighbor, giving an odd chord of span three. This proves the claim. Apply Lemma~\ref{lem:gap} with $h=9,p=2$.
\end{proof}

\section{Aligning coefficients on a split graph}\label{sec:alignment}

The next lemma isolates the algebra needed at a clique separator. Adding $\lambda+\alpha_x+\alpha_y$ to the coefficient of every edge $xy$ changes the sum on any perfect matching by the same constant. We need a partial converse on the edges introduced when a component is replaced by a smaller one.

\begin{lemma}[Coefficient alignment]\label{lem:align}
Let $J$ be a split graph with clique $S$ and independent set $I$. Assume $J$ has a perfect matching and the neighborhoods $T_i\subseteq S$ of $i\in I$ are laminar. Call an edge \emph{allowed} if some perfect matching of $J$ contains it. Let $\delta:E(J)\to\F$ have the same sum on all perfect matchings of $J$. There exist $\lambda\in\F$ and values $\alpha_v\in\F$ such that
\begin{equation}\label{eq:potential}
                        \delta_{xy}=\lambda+\alpha_x+\alpha_y
\end{equation}
for every allowed edge inside $S$ and every allowed edge incident to an $i\in I$ with $T_i=S$.
\end{lemma}

\begin{proof}
Call the vertices in $I$ rows and those in $S$ columns. A perfect matching assigns each row a distinct neighboring column and pairs the remaining columns arbitrarily. If $S$ is empty there is nothing to show.

\paragraph{Feasible assignments.}
Set $\mathcal T=\{T_i:i\in I\}\cup\{S\}$ and let
\[
                    s(U)=|U|-|\{i:T_i\subseteq U\}|
                    \qquad(U\in\mathcal T).
\]
These slacks are nonnegative. A partial assignment of distinct rows to distinct neighboring columns extends to a full assignment if and only if for each $U\in\mathcal T$,
\begin{equation}\label{eq:slack}
 |\{i\mapsto x\text{ fixed}: x\in U,\ T_i\not\subseteq U\}|\le s(U).
\end{equation}
Necessity follows by counting columns in $U$. For sufficiency, process the unfixed rows in nondecreasing order of neighborhood size. At a row with neighborhood $U$, any previously processed, initially unfixed row using a column of $U$ has neighborhood contained in $U$, by laminarity. Counting also the fixed rows, inequality~\eqref{eq:slack} leaves at least one column for the current row.

Write $W_i$ for the set of columns to which $i$ can be assigned. Applying~\eqref{eq:slack} to a single assignment gives
\[
 W_i=T_i\setminus\bigcup\{U\in\mathcal T: U\subsetneq T_i,\ s(U)=0\}.
\]
If $T_i\subseteq T_j$ and $W_i\cap W_j\ne\emptyset$, then $W_i\subseteq W_j$. Indeed, a tight set removed from $T_j$ that meets $T_i$ must either contain $T_i$, contradicting the intersection, or be a proper subset removed from $T_i$ as well. In particular the nonempty sets $W_i$ are laminar.

\paragraph{Separating the row and column coefficients.}
Take distinct rows $i,j$ with $T_i\subseteq T_j$ and $W_i\subseteq W_j$. For $x,y\in W_i$ distinct, we can assign these two columns to $i,j$ in either order unless a set $U\in\mathcal T$ with $U\subsetneq T_i$ and $s(U)=1$ contains both. To see this, each single assignment is feasible. Hence any violation of~\eqref{eq:slack} must count both assignments as entering the same set of slack one. Laminarity gives precisely the stated obstruction.

Group the elements of $W_i$ according to the maximal such slack-one sets, making each remaining column a group of its own. The feasible pairs are exactly the pairs in different groups. There are at least two groups. Assign $j$ to any column of $W_i$ and extend to a full assignment. Row $i$ must then use another column of $W_i$, giving a feasible pair. The graph of feasible pairs is therefore connected. For each such pair, interchanging the two assignments in a perfect matching gives
\[
                        \delta_{ix}+\delta_{jx}=\delta_{iy}+\delta_{jy}.
\]
The sum on the left is constant over $x\in W_i$.

For every inclusion-maximal allowed set $W_j$ choose a representing row $j$ with $T_j$ maximal among the rows having that allowed set. Distinct maximal allowed sets are disjoint. Put $p_x=\delta_{jx}$ on each of them and $p_x=0$ on the remaining columns. If $W_i\subseteq W_j$, then $T_i\subseteq T_j$ by laminarity, the intersection property above and the choice of representative. It follows that there are $t_i\in\F$ with
\[
                   \delta_{ix}=t_i+p_x\qquad(x\in W_i).
\]
Add $t_i$ at row vertices and $p_x$ at column vertices to every incident coefficient. This changes the sum on all perfect matchings by a fixed constant and makes every allowed row--column coefficient zero. Write $w_{xy}=\delta_{xy}+p_x+p_y$ for the resulting column--column coefficients.

\paragraph{Pairing unused columns.}
Let $h=|S|-|I|$, the even number of unused columns. If $h=0$ no column--column edge is allowed, and if $h=2$ all allowed ones have the same coefficient. Suppose now that $h\ge4$. Let $\mathcal B$ be the family of sets of unused columns arising from full assignments. These are the bases of a matroid. For $B,B'\in\mathcal B$ and $x\in B\setminus B'$, follow the alternating path from $x$ in the symmetric difference of the two assignments. Both assignments cover all rows, so its other endpoint is some $y\in B'\setminus B$. Exchanging along the path gives $B-x+y\in\mathcal B$, proving the basis exchange axiom.

We use elementary matroid facts~\cite{Oxley}. A set is independent if contained in a basis. After ignoring columns in no basis, the graph of independent pairs is complete multipartite, with the parallel classes as parts. Indeed, dependence of pairs of distinct nonloops is transitive by rank submodularity. The independent pairs are exactly the allowed column--column edges, since any pair of unused columns can be matched together.

In each $B\in\mathcal B$, changing the pairing on four columns gives
\[
           w_{xy}+w_{uv}=w_{xu}+w_{yv}=w_{xv}+w_{yu}.
\]
Thus triangles sharing an edge in $B$ have equal edge sums. All triples of a basis can be joined by changing one element at a time, so all triangles in $B$ have the same sum. Bases are connected by single-element exchanges, and adjacent bases share at least three columns. It follows that all independent triples have the same triangle sum $\lambda$. If the three pairs of a triple are independent but the triple has rank two, choose a column outside its closure. Such a column exists since $h\ge4$. It forms an independent triple with each pair. Adding the three triangle identities in $\F$ gives the same sum $\lambda$ on the original triple.

Consequently $w_{xy}+\lambda$ has zero sum on each triangle of the graph of independent pairs. The same holds on every cycle. In fact every cycle of length at least five in a complete multipartite graph has a chord, and a chordless four-cycle uses only two parts and can be decomposed using a vertex in a third part. There are at least $h$ parts. Taking sums of $w+\lambda$ along paths from a fixed vertex therefore gives potentials $q_x$ with
\begin{equation}\label{eq:columns}
                          w_{xy}=\lambda+q_x+q_y
\end{equation}
on all allowed column--column edges. Put $q_x=0$ on the ignored columns. For $h=2$ use the common coefficient as $\lambda$ and $q=0$. For $h=0$ use $\lambda=0$ and $q=0$.

\paragraph{Rows adjacent to every column.}
If there is no such row, taking $\alpha_x=p_x+q_x$ on columns proves the result. Otherwise we show $w_{xy}=\lambda$ on all allowed column--column edges. This is already true for $h\le2$. For $h\ge4$, summing~\eqref{eq:columns} over a pairing of $B$ gives $(h/2)\lambda+\sum_{x\in B}q_x$. Hence $\sum_{x\in B}q_x$ is constant on bases. In an assignment leaving $B$ unused, let a row adjacent to all columns use $y$. Exchanging $y$ with any $x\in B$ gives another basis, so $q_x=q_y$ for every $x\in B$. Now~\eqref{eq:columns} is constant on pairs in $B$, as claimed. Undoing the earlier vertex additions, take $\alpha_x=p_x$ on columns and $\alpha_i=t_i+\lambda$ on the rows adjacent to all columns. The other row potentials may be arbitrary.
\end{proof}

\section{Gluing the affine representations}\label{sec:glue}

We prove Theorem~\ref{thm:affine}. Throughout this section assume the interval $[L,U]$ contains no attainable count of parity $\beta$. Write $f$ as in~\eqref{eq:f}.

\begin{lemma}[Rectangle identity]\label{lem:rectangle}
Suppose two disjoint vertex sets each admit two choices of an internal perfect matching. Fix a perfect matching on the remaining vertices, and write $M_{ij}$, $i,j\in\{0,1\}$, for the four combined choices. If $G\in\classC$, then
\[
                           \sum_{i,j\in\{0,1\}} f(M_{ij})=0
                           \qquad\text{in }\F .
\]
\end{lemma}
\begin{proof}
By heredity and Lemma~\ref{lem:four}, connect the choices in each set by a sequence of four-cycle flips. The two sequences give a rectangular grid of perfect matchings. On any elementary rectangle the largest and smallest counts differ by at most four. Since $U-L\ge24$, either all four counts are at most $U$ or all four are at least $L$. The function $f$ agrees throughout that rectangle with the same affine expression from~\eqref{eq:cert}. Its four values sum to zero, since each edge occurs an even number of times. Summing over the grid cancels all values except the four corners. Coincident choices give the identity directly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:affine}]
The direction from consistency to absence was proved after the statement. For the converse, we show by induction on $|V(G)|$ that $f$ is affine. We will use the following restriction rule. If we delete the endpoints of a fixed matching $J'$ and always restore $J'$, use the interval $[L-r(J'),U-r(J')]$ and parity $\beta-r(J')$ in the smaller graph. The absence assumption is inherited, and the new function on $M'$ equals $f(M'\cup J')$.

\paragraph{Reduction to a clique separator.}
An empty set of perfect matchings or the empty graph is immediate. A degree-one vertex forces its incident edge, so the restriction rule and induction apply. Assume a perfect matching exists and every degree is at least two. If the graph is disconnected, take $S=\emptyset$. If it has a cut vertex, take $S$ to be that vertex. In both cases at least two full components contain edges.

In the 2-connected case, if no such clique $S$ exists, Lemma~\ref{lem:pieces} bounds gaps of the prescribed parity by $24$. Counts of this parity cannot occur on both sides of the missing interval of width at least $24$. Hence $f$ is identically zero or agrees everywhere with $1+\beta+r(M)$ in $\F$. Both functions are affine.

It remains to handle a clique $S$ with two full components $A,B$ each containing an edge. For a component $C$ of $G-S$, write $T_C=N(C)\cap S$. By Lemma~\ref{lem:uniform}, every vertex in $C$ that sees $S$ sees precisely $T_C$, these sets are laminar and $T_A=T_B=S$.

\paragraph{Fixed matchings inside the components.}
In $C$ choose a matching $J_C$ leaving as few vertices as possible uncovered subject to every uncovered vertex having a neighbor in $S$. Feasibility follows by restricting any perfect matching of $G$. Its uncovered set $D_C$ is independent, since we could otherwise add an edge. In particular $J_A,J_B$ are nonempty.

Given $M\in\PM(G)$, let $S_C$ be the vertices of $S$ matched into $C$ by $M$. We have $|S_C|\ge|D_C|$ and the difference is even, by comparing matchings within $C$. On $C\cup S_C$ we can replace $M$ by $J_C$ together with an edge set $K_C$ that matches $D_C$ to distinct vertices of $S_C$ and pairs the remaining vertices of $S_C$ internally. Uniformity and the clique property justify all these edges. Call this operation compressing $C$. For different components these operations use disjoint vertex sets.

\paragraph{Two smaller graphs.}
Write $V(J_C)$ for the endpoints of $J_C$ and define
\[
 H_A=G-V(J_B),\qquad H_B=G-V(J_A),\qquad
 H_0=G-(V(J_A)\cup V(J_B)).
\]
Both $H_A,H_B$ are strictly smaller induced subgraphs. By induction and the restriction rule there are affine expressions $z^A,z^B$ such that
\begin{align*}
 z^A(N)&=f(N\cup J_B) &&(N\in\PM(H_A)),\\
 z^B(N)&=f(N\cup J_A) &&(N\in\PM(H_B)).
\end{align*}
The expressions need not have the same edge coefficients on their overlap. We next align precisely the coefficients needed to undo compression.

\paragraph{Alignment on the overlap.}
Let $J$ be the graph induced by $S\cup\bigcup_C D_C$. It is split, with independent rows $\bigcup_C D_C$ and laminar row neighborhoods. Compressing every component and removing the fixed internal edges gives a perfect matching of $J$. On the edges of $J$ put $\delta_e=z^A_e+z^B_e$. For each $N\in\PM(J)$ we have
\[
 z^A\left(N\cup\bigcup_{C\ne B}J_C\right)
 = f\left(N\cup\bigcup_C J_C\right)
 = z^B\left(N\cup\bigcup_{C\ne A}J_C\right).
\]
All contributions other than the coefficients on $N$ are fixed. Thus $\delta$ has constant sum on $\PM(J)$. Lemma~\ref{lem:align} applies to allowed edges inside $S$ and those between $D_A\cup D_B$ and $S$, since these rows see all of $S$. Any edge of these types that occurs in a perfect matching of $H_0$ is allowed in $J$. To see this, compress every other component in that matching. No such operation touches the edge, since its endpoints are already matched to each other.

Extend the resulting potentials by zero to the other vertices of $H_B$. Add $\lambda+\alpha_x+\alpha_y$ to every edge coefficient $z^B_{xy}$ in $H_B$ and add
\[
                   \lambda |V(H_B)|/2+\sum_{x\in V(H_B)}\alpha_x
\]
to its constant term, with the integer multiplier evaluated before reduction modulo two. Every perfect matching covers each vertex once, so the value of $z^B$ is unchanged. Its coefficients now agree with those of $z^A$ on all the specified edges.

\paragraph{Returning to an arbitrary matching.}
Partition $M$ into edges $E_A$ incident to $A$, edges $E_B$ incident to $B$, and the remaining edges $E_*$. Use the same choices $K_A,K_B$ for every compression of a given component. Compressing $B$, $A$, or both and then removing the corresponding fixed internal edges gives the matchings
\begin{align*}
 M_A&=E_A\cup E_*\cup K_B &&\in\PM(H_A),\\
 M_B&=E_B\cup E_*\cup K_A &&\in\PM(H_B),\\
 M_0&=E_*\cup K_A\cup K_B &&\in\PM(H_0).
\end{align*}
Apply Lemma~\ref{lem:rectangle} on $A\cup S_A$ and $B\cup S_B$, including the fixed internal edges when taking the four full matchings. It gives
\begin{equation}\label{eq:gluing}
                 f(M)=z^A(M_A)+z^B(M_B)+z^A(M_0\cup J_A).
\end{equation}
The two copies of $K_B$ cancel within $z^A$. The copies of $K_A$ cancel by alignment, since $K_A\subseteq M_0$. The terms on $E_*$ from $z^A$ cancel as well. Expanding~\eqref{eq:gluing} therefore gives
\[
 f(M)=z^B_0+\sum_{e\in J_A}z^A_e
              +\sum_{e\in E_A}z^A_e
              +\sum_{e\in E_B\cup E_*}z^B_e .
\]
The first two terms are fixed, and the choice of coefficient for a matching edge depends only on whether it meets $A$. This is an affine expression on all perfect matchings of $G$, completing the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The class $\classC$ is hereditary. Lemma~\ref{lem:four} gives $D=2$, so we can use Lemma~\ref{lem:reserve}. For $p=1$ use the ordinary extrema test. For $p=2$ take $L=U-24$ and $\beta=U\bmod 2$. Theorem~\ref{thm:affine} and Proposition~\ref{prop:separate} show that~\eqref{eq:interval} is feasible precisely when the tested system is inconsistent. All calls to Theorem~\ref{thm:gyz} have just one forbidden value. The two named subclasses exclude $F$ as observed in the introduction.
\end{proof}

\section{Reductions at small width}\label{sec:reductions}

A rank-decomposition is a subcubic tree with the graph vertices as leaves. Its width is the maximum cut-rank over the bipartitions of the leaves given by tree edges. The rank-width $\rw(G)$ is the minimum such width. For clique-width, we use vertex creation with a label, disjoint union, relabeling and complete join between two distinct labels~\cite{CO}. In a linear expression, each union adds a single vertex. The minimum numbers of labels are denoted by $\clw(G)$ and $\lcw(G)$, respectively.

In both reductions assume the input $G$ has even order $N\ge2$ and vertex set $\{1,\ldots,N\}$. Trivial inputs can be decided directly and mapped to fixed positive or negative instances of the corresponding construction. The output colorings are specified separately from all width decompositions.

\subsection{An arm for each pair of vertices}

For each unordered pair $e=\{i,j\}$ with $i<j$, including nonedges, create an arm of $2N+1$ layers
\[
                         X_{e,0},X_{e,1},\ldots,X_{e,2N}
\]
of two vertices each. Add a blue edge inside the first layer. All later layers are independent. Join each pair of consecutive layers completely. The four edges from $X_{e,t}$ to $X_{e,t+1}$ are red if $e$ is a red edge of $G$ and $t$ is even. Otherwise they are blue.

Create an independent set $U=\{u_1,\ldots,u_N\}$ and join it completely to the union of all last layers. Write $X_{e,2N}=\{a_e,b_e\}$. For every $e=\{i,j\}\in E(G)$ color $a_eu_i,b_eu_j$ blue. All remaining edges to $U$ are red. There are no further edges. Denote the result by $H$. Its order is $N+(4N+2)\binom{N}{2}$ and its uncolored graph depends only on $N$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \y in {0,1.12}\foreach \z in {0,1.12}{
 \draw[redline] (0,\y)--(1.85,\z);
 \draw[blueline] (1.85,\y)--(3.7,\z);
 \draw[blueline] (6.0,\y)--(7.85,\z);}
\draw[blueline] (0,0)--(0,1.12);
\foreach \y in {0,1.12}\foreach \z in {-.58,1.7}{\draw[redline] (7.85,\y)--(10.55,\z);}
\draw[redline] (7.85,1.12)--(10.55,.18);
\draw[redline] (7.85,0)--(10.55,.94);
\draw[blueline] (7.85,1.12)--(10.55,.94);
\draw[blueline] (7.85,0)--(10.55,.18);
\foreach \x in {0,1.85,3.7,6.0,7.85}\foreach \y in {0,1.12}{\node[vtx] at (\x,\y) {};}
\foreach \z in {-.58,.18,.94,1.7}{\node[vtx] at (10.55,\z) {};}
\foreach \x/\j in {0/0,1.85/1,3.7/2,6.0/{2N-1},7.85/{2N}}{\node at (\x,-.87) {$X_{e,\j}$};}
\node at (4.85,.56) {$\cdots$};
\node at (10.55,2.1) {$U$};
\node[anchor=west] at (10.68,.94) {$u_i$};
\node[anchor=west] at (10.68,.18) {$u_j$};
\node[above] at (7.85,1.22) {$a_e$};
\node[below] at (7.85,-.08) {$b_e$};
\end{tikzpicture}
\caption{An arm for a red input edge $e=\{i,j\}$. All arms use the same set $U$. Solid edges are red and dashed edges blue. For a blue input edge the four solid edges between the first two layers become blue. For a nonedge all edges to $U$ are red.}\label{fig:arm}
\end{figure}

\begin{lemma}\label{lem:cost}
$G$ has a perfect matching of red count $k$ if and only if $H$ has one of red count $2Nk$.
\end{lemma}
\begin{proof}
In a perfect matching $M'$ of $H$, each arm uses an even number of edges to $U$ since the arm has even order. Only the last two vertices see $U$, so either both are matched to $U$ or neither is. Call the arm selected in the first case.

On a selected arm, layer $2N-1$ must match entirely to layer $2N-2$, and peeling off these layers forces the successive pairs down to layers $1$ and $0$. Thus the matching uses two edges at each even lower index. On an unselected arm the last layer matches entirely to the preceding layer. Peeling in the same way forces two edges at each odd lower index and the blue first-layer edge.

Let $s$ be the number of selected arms corresponding to red input edges and $b$ the number of selected red edges incident to $U$. Then
\[
                      r(M')=2Ns+b,\qquad 0\le b\le N<2N .
\]
The target $2Nk$ forces $b=0$ and $s=k$. Every selected arm must therefore represent an input edge, and its two blue edges to $U$ cover precisely the corresponding pair of vertices. Since every vertex of $U$ is covered once, this recovers a perfect matching in $G$. Conversely, select the arms of any solution in $G$, use their prescribed blue edges to $U$, and fill all arms in the patterns above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Lemma~\ref{lem:cost} proves correctness. Every triangle consists of the first edge of an arm and one vertex of layer~$1$ of that arm. Thus the clique number is three, and no vertex belongs to four triangles as the center of $F_4$ would. The first two layers and one vertex of layer~$2$ induce $F$. The set of all first edges is an induced matching. After deleting it, layer parity gives a bipartition by placing $U$ on the odd side.

For rank-width, make a rooted binary tree for each arm by grouping the two vertices of each layer, then combining the layers in prefix order. Combine the completed arms in a binary tree. Combine the vertices of $U$ in a second tree and join the two trees under a root. Suppress the root of degree two. At a cut isolating a layer, its two vertices have identical outside neighborhoods. A cut isolating a proper arm prefix sees only the complete join to the next layer. A cut isolating completed arms or a subset of $U$ sees only the appropriate complete bipartite graph between terminals and $U$. Singletons cause no difficulty. Every cut has rank at most one. The argument is unchanged by deleting all first edges, so both graphs are distance-hereditary~\cite{Oum}.

For clique-width three, construct each arm independently with labels $A,B,D$. Build the first edge with two labels and merge both endpoints into $A$. At each step add the next independent pair with label $B$, join $A$ to $B$, and relabel $A$ to $D$ and then $B$ to $A$. At completion only the terminal layer has label $A$. Take the disjoint union of the arms, add $U$ with label $B$, and join $A$ to $B$.

For linear rank-width, order the arms consecutively, each in increasing layer order, and put $U$ last. At a cut inside one arm there are at most three different nonzero rows, contributed by the completed terminals, the preceding layer of the current arm and the part of its current layer already placed. A cut inside $U$ has rank at most one. These constructions can all be output in polynomial time.
\end{proof}

\subsection{Linear rank-width two without distance heredity}

\begin{proof}[Proof of the reduction in Theorem~\ref{thm:linear}]
Replace each input vertex $v$ by a path
\[
                       x_{v,0},\ldots,x_{v,2N}.
\]
Its edge at lower index $i$ is blue for even $i$ and red for odd $i$. Write $R_v=x_{v,0}$ and $B_v=x_{v,2N}$. Make all $2N$ endpoints a single clique. Its only blue edges are $R_uR_v$ for red input edges $uv$ and $B_uB_v$ for blue input edges $uv$.

Each path has odd order, so exactly one endpoint must use a clique edge. If it is $R_v$, the path contributes $N$ red edges internally. If it is $B_v$, the path contributes zero. With $s$ endpoints of type $R_v$ matched in the clique and $b$ red clique edges used, the total is $Ns+b$ with $0\le b\le N/2<N$. The target $2Nk$ forces $s=2k$ and $b=0$. The blue clique edges now give a perfect matching of the input with $s/2=k$ red edges, and any such matching extends back by using the corresponding endpoint at each path.

Order the paths consecutively, each in path order. At each prefix cut the edges are the disjoint union of a complete bipartite cut within the endpoint clique and at most one path edge. The cut-rank is at most two by subadditivity of rank. Each path together with the edge joining its endpoints induces a cycle of length $2N+1\ge5$, so the reduction does not preserve distance heredity.
\end{proof}

\subsection{Why the arm ordering cannot reach width two}

The bound of three in Theorem~\ref{thm:lower} is tight for the constructed graphs. The obstruction comes from different arms requiring large cuts at different points in the ordering.

\begin{proposition}\label{prop:width}
For $N\ge4$, the graph $H$ of Theorem~\ref{thm:lower} satisfies
\[
                           \lrw(H)=3,\qquad \lcw(H)=4 .
\]
\end{proposition}
\begin{proof}
For the linear clique-width upper bound use the arm construction with one additional label $P$ for the terminals of completed arms. Each independent pair can be added one vertex at a time before the join. At the end of each arm relabel its terminals from $A$ to $P$. Finally add the vertices of $U$ one at a time with label $B$, join $B$ to $P$ and move $B$ to $D$.

Fix any vertex order. In each of four distinct arms take the first five layers, forming induced subgraphs $Y_1,\ldots,Y_4$. Each is 2-connected, since removing one vertex leaves every layer nonempty. Each contains an induced $2K_2$, using one edge between layers $0,1$ and one between layers $3,4$. Lemma~\ref{lem:ordered} excludes such a pair in a 2-connected graph of linear rank-width at most one. Indeed, the leftmost of the four endpoints must see the later endpoint of the other edge.

For each $Y_i$ take a prefix cut of rank at least two in the restricted order and locate it in the full order immediately after the last included vertex of $Y_i$. The four positions are distinct. Renumber the arms according to these positions. At the third position, some vertex of $Y_1$ lies on the left and some vertex of $Y_4$ lies on the right. Join them within their two arms and one vertex of $U$. This path is anticomplete to $Y_3$. A crossing edge of the path therefore adds an independent row and column to a rank-two submatrix from $Y_3$. This proves the linear rank-width lower bound.

At the same cut, if $Y_1,Y_2$ both straddle the cut, their connectedness gives rank at least one each, in addition to the rank two from $Y_3$. These three submatrices form a block diagonal submatrix. Otherwise one of $Y_1,Y_2$ lies wholly on the left, and its first layer supplies a zero row in addition to at least three independent rows. In either case there are at least four distinct rows. In any linear expression creating vertices in the chosen order, vertices sharing a label before the next creation must have identical final neighborhoods among future vertices. Hence at least four labels are needed.
\end{proof}

\subsection{A quadratic-size reduction with a terminal clique}

If the clique number is unrestricted, one arm per input vertex suffices. In this variant the multiplicity of every input solution is the same. Write $m_k(G)$ for the number of perfect matchings of red count $k$.

\begin{proposition}\label{prop:alternative}
From an $N$-vertex instance with $N\ge2$ even one can construct a distance-hereditary graph $H'$ of order $N(4N+3)$ in $O(N^2)$ time such that
\[
                        m_{4Nk}(H')=2^{N^2}m_k(G).
\]
For $N\ge4$ it satisfies $\lrw(H')=3$ and $\lcw(H')=4$.
\end{proposition}
\begin{proof}
Take one arm per vertex $v$, with the internal colors used for a red input edge in Figure~\ref{fig:arm}. Denote its terminals by $a_v,b_v$. Add one vertex $c_v$ per arm and make all $3N$ vertices $a_v,b_v,c_v$ a single clique. Its blue edges are exactly
\[
 \{b_vc_v: v\in V(G)\}\ \cup\
 \{a_ua_v: uv\text{ is red in }G\}\ \cup\
 \{c_uc_v: uv\text{ is blue in }G\}.
\]
In particular the edge inside a terminal pair is a clique edge.

As in Lemma~\ref{lem:cost}, either both terminals use clique edges or neither does. Call an arm of the first type selected. With $s$ selected arms and $b$ red clique edges used, the red count is $2Ns+b$, where $b\le3N/2<2N$. The target forces $b=0$ and $s=2k$. On each selected arm $b_v$ must match $c_v$, leaving the selected $a$-vertices to encode the red input edges. The remaining $c$-vertices encode the blue input edges. This is a bijection between input solutions and the possible choices of clique edges at the target count. Each arm has exactly $N$ pairs of layers matched to each other, each with two possible bijections. All remaining internal choices are forced. The multiplicity is therefore $(2^N)^N$.

Use the same binary decomposition of each arm as in Theorem~\ref{thm:lower}, and combine completed arms and singletons $c_v$ in any binary tree. Every cut outside the arm subtrees sees only a cut of the clique, so rank-width is one. For a linear expression, use labels $A,B,D$ as before and $P$ for completed clique vertices. Add each terminal separately with label $B$, join it to $A$ and $P$, and merge it into $P$. Once both terminals have been added move $A$ to $D$. Add each $c_v$ to the clique in the same way, omitting the join to $A$. The creation order has at most three nonzero row types at each cut since label $D$ has no future neighbors. For the lower bounds in Proposition~\ref{prop:width}, join the first and fourth arms through an edge of the terminal clique. The rest of the argument is unchanged.
\end{proof}

\section{Discussion}\label{sec:discussion}

The reductions separate two ways of restricting rank-width. With a linear layout alone, width one admits an algorithm and width two captures the general problem. Within distance-hereditary graphs the reductions use linear rank-width three. Does \EM{} admit a deterministic polynomial-time algorithm on distance-hereditary graphs of linear rank-width at most two?

A second question concerns the scope of affine separation. The rectangle identity follows from short flips, but extending local affine functions also required a specific description of their coefficient differences on the overlap. It would be useful to identify further hereditary classes in which these two steps can be proved separately. Even in $\classC$, reducing the number of guesses in Lemma~\ref{lem:reserve} would substantially improve the running time.

\section*{Use of artificial intelligence}

The author proposed studying \EM{} through clique-width, linear rank-width and subclasses of distance-hereditary graphs. OpenAI's ChatGPT was used extensively to develop the algorithms, reductions and proofs, to write and run finite checks, and to draft and edit the manuscript. The finite enumeration used in Lemma~\ref{lem:tidy} is specified in full in its proof.

\end{document}